\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{194B65}
\definecolor{accent}{HTML}{997035}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Sharp dimension dependence of the John-Nirenberg inequality on Euclidean balls},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Local and global bounded mean oscillation on Euclidean balls},
  pdfkeywords={John-Nirenberg inequality, BMO, dimension dependence, Euclidean balls, heat kernel, Brownian bridge}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[The John--Nirenberg inequality on Euclidean balls]{Sharp dimension dependence of the\\
John--Nirenberg inequality on Euclidean balls}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\thanks{\href{https://github.com/alizeisnotalice/euclidean-ball-john-nirenberg-lean/blob/fa4930c76d4d4921df90b6f554d22fda8262b662/EuclideanBallJN.lean\#L41-L63}{Lean~4 proof}%
\enspace\textperiodcentered\enspace
\href{https://alizeisnotalice.github.io/euclidean-ball-john-nirenberg-lean/blueprint/}{Blueprint}%
\enspace\textperiodcentered\enspace
\urlstyle{same}\url{https://github.com/alizeisnotalice/euclidean-ball-john-nirenberg-lean}.}

\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.82\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.25\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\F}{\mathcal F}
\newcommand{\one}{\mathbf 1}
\newcommand{\BMO}{\mathrm{BMO}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\glob}{\mathrm{glob}}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\osc}{osc}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\begin{document}

\begin{abstract}
We determine how the John--Nirenberg inequality on Euclidean balls
depends on the dimension $d$. We fix the prefactor in the tail bound
$2\exp(-t/D)$ and normalize the mean oscillation to be at most one.
If the oscillation is tested on all subballs of a given ball, the optimal
denominator $D$ has order $\sqrt d$. If the oscillation is controlled
on every ball in $\mathbb R^d$, its order is $\log d/\log\log d$.
The bounds are uniform for normalized $L^p$ oscillation,
$1\le p\le2$.
The upper bounds follow from an interior Gaussian estimate and a
stopped Brownian martingale. The lower bounds use logarithmic
profiles near a sphere, supported on a cap in the local case and
in a thin slab in the global case.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Suppose the mean oscillation of $f$ is at most one on every ball
contained in the unit ball $U$ of $\R^d$. How much smaller can we
make the tail bound for $|f-f_U|$ if the same hypothesis holds on
every ball in $\R^d$? In both settings the John--Nirenberg inequality
gives exponential decay. We show that, with the prefactor fixed, the
ratio of the local and global decay scales grows like
$\sqrt d\,\log\log d/\log d$.

\subsection{The two constants}
All balls are solid Euclidean balls of finite positive radius, with
arbitrary centers. Write $\Prob_B$ for normalized Lebesgue measure
on $B$ and $\E_B$ for the corresponding expectation. For real-valued
functions and $1\le p\le2$, set
\[
 f_B=\E_B f,\qquad
 \osc_p(f;B)=\bigl(\E_B|f-f_B|^p\bigr)^{1/p}.
\]
For a ball $B_0$ and $f\in L^p(B_0)$ define
\[
 N_{p,B_0}(f)=\sup_{B\subseteq B_0}\osc_p(f;B).
\]
The family includes $B_0$ itself. For $f\in L^p_{\loc}(\R^d)$ set
$N_p(f)=\sup_{B\subset\R^d}\osc_p(f;B)$. We consider the inequality
\begin{equation}\label{eq:target}
 \Prob_Q\{|f-f_Q|>t\}\le 2\exp(-t/D),\qquad t>0 .
\end{equation}
Let $D_p^{\loc}(d)$ be the infimum of the $D>0$ for which
\eqref{eq:target} holds on $Q=B_0$ for every $B_0$ and every
$f$ with $N_{p,B_0}(f)\le1$. No extension of $f$ is assumed.
Let $D_p^{\glob}(d)$ be the corresponding infimum when
$N_p(f)\le1$ and $Q$ ranges over all balls in $\R^d$.

\begin{theorem}\label{thm:main}
There are absolute constants $c,C>0$ and $d_0$ such that, for every
$d\ge d_0$ and $1\le p\le2$,
\begin{align}
 c\sqrt d &\le D_p^{\loc}(d)\le C\sqrt d,\label{eq:local}\\
 c\,\frac{\log d}{\log\log d}
 &\le D_p^{\glob}(d)\le C\,\frac{\log d}{\log\log d}.
 \label{eq:global}
\end{align}
\end{theorem}

In each setting H\"older's inequality gives
$D_2(d)\le D_p(d)\le D_1(d)$. It suffices to prove the upper bounds
for $p=1$ and the lower bounds for $p=2$. All logarithms are natural.
The positive absolute constants $c,C$ may change at each occurrence.
We write $A\lesssim B$ for $A\le CB$ and $A\asymp B$ if both
$A\lesssim B$ and $B\lesssim A$.

\subsection{Dimension and the prefactor}
Replacing $2$ in \eqref{eq:target} by any fixed $A>1$ changes
either optimal denominator by at most a factor depending only on $A$.
Indeed, for $A,A'>1$ and $\theta=\min\{1,\log A'/\log A\}$,
\[
 \min\{1,Ae^{-u}\}\le (Ae^{-u})^\theta\le A'e^{-\theta u}
 \qquad (u>0).
\]
Set $u=t/D$ and interchange $A$ and $A'$ for the reverse comparison.
For $A=1$ no finite denominator works. The function
$f(x)=\operatorname{sgn}(x_1)$ satisfies $N_p(f)\le N_2(f)\le1$
since its variance on every ball is at most one. On $U$ it takes
the values $\pm1$ with equal probability, so the tail is one for
$0<t<1$.

John and Nirenberg \cite{JN} introduced the exponential estimate
for functions of bounded mean oscillation on cubes. The question
whether both constants can be taken independent of dimension
appears explicitly in Cwikel \cite[Question J-N]{Cwikel}.
For axis-parallel cubes, Peng, Tang and Zheng
\cite[Theorem~1.1]{PTZ} give a dimension-free inequality using
only subcubes of the given cube. For Euclidean balls,
Theorem~\ref{thm:main} rules out such a bound even under the
whole-space hypothesis.

For balls in $\R^d$, Slavin and Zatitskii \cite{SZ} related the
quadratic $\BMO$ seminorm to its heat-kernel analogue. Their
John--Nirenberg constant is the supremum of the rates $\lambda$
for which
\[
 \Prob_B\{|f-f_B|>t\}\le A_d e^{-\lambda t}
 \quad\text{whenever }N_2(f)\le1
\]
with some finite $A_d$. They obtained a lower bound of order
$d^{-1/2}$ for this rate \cite[Theorem~4.4]{SZ}.
Remark~\ref{rem:rate} gives an absolute positive rate with
$A_d=C\sqrt d$ even for $N_1(f)\le1$. The example in
Section~\ref{sec:globalexample} has deviations of order $\log d$
on a set of relative measure at least $c/(\log d)^2$. At any
fixed positive rate the prefactor must therefore grow at least as
a positive power of $d$.

\subsection{Outline of the proof}
The main estimate is local. When $B(z,64s)$ is available, we obtain
a dimension-free exponential tail under the Gaussian of covariance
$s^2 I_d/d$ centered at $z$ and conditioned to lie in $B(z,2s)$.
The difficulty in passing from ball averages to Gaussian averages
is radial. The typical relative width of a uniform ball near its
boundary is of order $1/d$, whereas that of a Gaussian about its
typical radius is of order $1/\sqrt d$. Moving the center of an
auxiliary ball produces precisely the second scale.
Section~\ref{sec:gauss} combines this observation with a Brownian
bridge estimate to obtain the interior inequality.

In the whole space we can apply this estimate directly at the scale
of the test ball. Inside a given ball we instead move the center
towards the boundary while decreasing the scale. Each comparison
of means costs a bounded amount over a relative displacement of
order $1/\sqrt d$. We then integrate kernels of a common final
scale. Section~\ref{sec:upper} carries this out and recovers the
prefactor in \eqref{eq:target} using the first moment on the test
ball. Sections~\ref{sec:localexample} and~\ref{sec:globalexample}
give the two examples.

\section{An interior exponential estimate}\label{sec:gauss}

Throughout Sections~\ref{sec:gauss} and~\ref{sec:upper} we assume
$d\ge d_0$ for a sufficiently large absolute constant $d_0$.
Let $\gamma_{z,s}$ be the law of $z+sG/\sqrt d$ for a standard
Gaussian vector $G$ in $\R^d$ and $s>0$. Write
\[
 \nu_{z,s}=\gamma_{z,s}(\,\cdot\mid B(z,2s)),\qquad
 m(z,s)=\int f\dd\nu_{z,s}.
\]
Since $\E|G|^2=d$, the conditioning retains at least $3/4$ of
the mass. We first work with bounded Borel functions. The passage to
integrable functions is given at the end of Section~\ref{sec:upper}.

\begin{proposition}\label{prop:interior}
Suppose that $B(z,64s)\subseteq B_0$ and $N_{1,B_0}(f)\le1$.
Then, for every $u>0$,
\begin{equation}\label{eq:int}
 \nu_{z,s}\{|f-m(z,s)|>u\}\le C e^{-cu},\qquad
 \int |f-m(z,s)|\dd\nu_{z,s}\le C .
\end{equation}
The constants are independent of the dimension and of the bound on $f$.
\end{proposition}

\subsection{Oscillation under a Gaussian}
Let $U=B(0,1)$ and $V_d=|U|$. For a probability measure $\mu$ write
$\mu g=\int g\dd\mu$. We use the full Gaussian law in the next lemma
to keep the class of measures closed under Brownian conditioning.

\begin{lemma}\label{lem:gauss}
Suppose $N_{1,U}(f)\le1$. Let $g$ be $f-f_U$ on $U$ and zero
elsewhere. There is an absolute $A\ge1$ such that
\begin{equation}\label{eq:gaussian}
 \int |g-\gamma_{z,s}g|\dd\gamma_{z,s}\le A
 \qquad\text{for } |z|\le\tfrac12,\quad 0<s\le\tfrac1{64}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $z$ and $s$ as in the lemma. The extension satisfies
$\|g\|_{L^1(\R^d)}\le V_d$, and all balls on which we estimate
mean oscillation will lie inside $U$.

\step{Angular oscillation}
Let $F$ be the radial average about $z$,
\[
 F(y)=\int_{O(d)}g\bigl(z+O(y-z)\bigr)\dd O,
\]
with Haar probability on $O(d)$. For $B=B(z,r)$ with $r\le1/4$,
rotation invariance and Jensen's inequality give $F_B=g_B$ and
$\E_B|F-g_B|\le \E_B|g-g_B|\le1$. Hence $\E_B|g-F|\le2$.
The superlevel sets of the Gaussian density restricted to $B(z,1/4)$
are balls of this type. Integrating in the level gives
\begin{equation}\label{eq:angular}
 \int_{B(z,1/4)} |g-F|\dd\gamma_{z,s}\le 2.
\end{equation}

\step{Radial oscillation}
Write $h=d^{-1/2}$ and $F(y)=v(\log(|y-z|/s))$ for $y\ne z$.
The radii $\rho_j=se^{jh}$ satisfy $\rho_j\le1/4$ exactly for
integers $j\le J=\lfloor h^{-1}\log(1/(4s))\rfloor$. Since
$s\le1/64$, we have $J\ge0$. For these indices set
\[
 E_j=B\left(z+\frac{\rho_j}{\sqrt2}e_1,\frac{\rho_j}{\sqrt2}\right),
 \qquad a_j=F_{E_j},\qquad
 I_j=[(j-1)h,(j+1)h].
\]
For the rotation $T_Oy=z+O(y-z)$, every $T_OE_j$ lies in $U$,
including at $j=J$, since $|z|+\sqrt2\,\rho_J<1$.
Averaging $g_{T_OE_j}$ over rotations gives $a_j$, so
\begin{equation}\label{eq:rotate}
 \E_{E_j}|F-a_j|
 \le\int_{O(d)}\E_{T_OE_j}|g-g_{T_OE_j}|\dd O\le1 .
\end{equation}

We claim that $\log(|X-z|/s)$ for $X$ uniform on $E_j$ has density
at least $c/h$ on $I_j$. The choice of $E_j$ makes $\rho_j$ the
distance from $z$ to a boundary point whose radius in $E_j$ is
orthogonal to $e_1$ (Figure~\ref{fig:offcenter}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
  \begin{scope}[x=1.07cm,y=1.07cm]
    \coordinate (z) at (0,0);
    \coordinate (b) at (1.38,0);
    \coordinate (x) at (1.38,1.38);
    \fill[ink!5] (b) circle[radius=1.38];
    \begin{scope}
      \clip (b) circle[radius=1.38];
      \fill[accent!22,even odd rule] (z) circle[radius=2.18097]
                                   (z) circle[radius=1.74638];
    \end{scope}
    \draw[ink,thick] (b) circle[radius=1.38];
    \draw[accent,densely dashed] (65:1.95161) arc (65:-53:1.95161);
    \draw[thin] (z)--node[midway,below=2pt] {$a$} (b)
              --node[midway,right=1.8pt] [fill=white,inner sep=0.65pt] {$a$} (x)
              --node[pos=.52,below right=-1pt] {$\rho_j$} cycle;
    \draw[thin] (1.24,0) -- (1.24,.14) -- (1.38,.14);
    \fill (z) circle (1.35pt) node[left=3pt] {$z$};
    \fill (b) circle (1.35pt);
    \fill (x) circle (1.35pt) node[above=3pt] {$x$};
    \node[ink] at (.94,-.79) {$E_j$};
    \node[anchor=west] at (3.08,-.03) {$a=\rho_j/\sqrt2$};
  \end{scope}
  \begin{scope}[shift={(7.65,-.90)},x=1.12cm]
    \fill[accent!16] (2,.08) rectangle (3,1.57);
    \foreach \x in {0,1,2,3,4}{
      \draw[black!38,densely dotted] (\x,.03)--(\x,2);
      \draw (\x,-.05)--(\x,.05);
    }
    \draw[->] (-.24,0)--(4.49,0) node[right] {$u/h$};
    \foreach \x/\l in {0/{j-2},1/{j-1},2/j,3/{j+1},4/{j+2}}
      \node[below=1pt] at (\x,0) {$\l$};
    \foreach \x/\y/\l in {0/1.92/{j-1},1/1.26/j,2/.60/{j+1}}{
      \draw[ink,line width=1.1pt] (\x,\y)--(\x+2,\y);
      \fill[ink] (\x,\y) circle[radius=1.6pt];
      \fill[ink] (\x+2,\y) circle[radius=1.6pt];
      \node[ink,fill=white,inner sep=.55pt] at (\x+1,\y+.24) {$I_{\l}$};
    }
  \end{scope}
\end{tikzpicture}
\caption{The shaded part of $E_j$ lies between radii $\rho_j e^{-h}$
and $\rho_j e^h$ about $z$. The dashed arc has radius $|x-z|=\rho_j$.
On the right, $I_j$ and $I_{j+1}$ overlap in length $h$.}
\label{fig:offcenter}
\end{figure}

To prove the claim, write
\[
 X-z=\frac{\rho_j}{\sqrt2}(e_1+R\Theta),
\]
where $\Theta$ is uniform on the unit sphere and independent of
$R$, with $\Prob(R\le r)=r^d$ for $0\le r\le1$. For fixed $R>0$
and $w=\log(|X-z|/\rho_j)$ we have
\[
 \Theta_1=\frac{2e^{2w}-1-R^2}{2R},
 \qquad \frac{\mathrm d\Theta_1}{\mathrm dw}=\frac{2e^{2w}}{R}.
\]
For $1-1/d\le R\le1$ and $|w|\le h$, the first expression has
absolute value at most $C/\sqrt d\le1/\sqrt2$ and the derivative
is bounded below by an absolute positive constant. Here we take
$d_0$ large enough that also $e^h<\sqrt2$, so the upper radius
$\rho_j e^h$ lies inside the radial range of $E_j$. The density
of $\Theta_1$ on $(-1,1)$ is
\[
 \frac{\Gamma(d/2)}{\sqrt\pi\,\Gamma((d-1)/2)}
 (1-u^2)^{(d-3)/2}.
\]
For $|u|\le C/\sqrt d$ it is at least $c\sqrt d$, by Stirling's
formula and $\log(1-x)\ge-2x$ on $[0,1/2]$. The specified range of
$R$ has probability at least $1-e^{-1}$. Since
$\log(|X-z|/s)=jh+w$, the claim follows.

Combining the density bound with \eqref{eq:rotate} yields
$\int_{I_j}|v-a_j|\dd u\le Ch$. Consecutive intervals overlap in
length $h$, so integrating both errors on their intersection gives
$|a_j-a_{j-1}|\le C$. Summing between $0$ and $j\le J$ gives
\begin{equation}\label{eq:radial}
 \int_{jh}^{(j+1)h}|v(u)-a_0|\dd u\le Ch(1+|j|).
\end{equation}

For the Gaussian $\gamma_{z,s}$, polar coordinates give the density
of $u=\log(|y-z|/s)$ as
\[
 w_d(u)=w_d(0)\exp\{-d\psi(u)\},\qquad
 \psi(u)=\tfrac12(e^{2u}-1)-u,\qquad
 w_d(0)=\frac{2(d/2)^{d/2}e^{-d/2}}{\Gamma(d/2)}\asymp h^{-1}.
\]
Taylor's theorem on $[-1,1]$ and convexity outside give
$\psi(u)\ge c\min\{u^2,|u|\}$. For $jh\le u\le(j+1)h$, let
$k=\max\{|j|-1,0\}$. Then $|u|\ge kh$, so
$d\min\{u^2,|u|\}\ge\min\{k^2,k\sqrt d\}\ge k$. Hence
$w_d(u)\le Ch^{-1}e^{-c|j|}$ on this interval.
The last interval $[Jh,(J+1)h]\subset I_J$ contains
$\log(1/(4s))$. Thus \eqref{eq:radial} covers the full range
$u\le\log(1/(4s))$, and we obtain
\begin{equation}\label{eq:angular2}
 \int_{B(z,1/4)}|F-a_0|\dd\gamma_{z,s}
 \le C\sum_{j\in\mathbb Z}(1+|j|)e^{-c|j|}\le C .
\end{equation}

\step{The exterior contribution}
Rotation averaging gives $\|F\|_1\le V_d$, whence
$|a_0|\le V_d/|E_0|=(\sqrt2/s)^d$. For $E=\R^d\setminus B(z,1/4)$,
\begin{align*}
 \int_E |g|\dd\gamma_{z,s}
 &\le V_d\left(\frac{d}{2\pi s^2}\right)^{d/2}
       e^{-d/(32s^2)}
 \le \left(\frac{\sqrt e}{s}e^{-1/(32s^2)}\right)^d,\\
 |a_0|\,\gamma_{z,s}(E)
 &\le \left(\frac{\sqrt2}{s}\right)^d
       \E e^{|G|^2/4}e^{-d/(64s^2)}
 =\left(\frac2s e^{-1/(64s^2)}\right)^d .
\end{align*}
Here $V_d\le(2\pi e/d)^{d/2}$ follows by integrating
$e^{-d|x|^2/2}$ on $U$ and on $\R^d$. Both bounds are at most
one for $s\le1/64$. Adding \eqref{eq:angular} and
\eqref{eq:angular2} proves $\int |g-a_0|\dd\gamma_{z,s}\le C$.
Replacing $a_0$ by the Gaussian mean costs at most a factor two.
\end{proof}

\subsection{Stopping and conditioning on the endpoint}
The preceding lemma controls the remaining oscillation of a heat
martingale as long as its Brownian path stays in the interior.
To recover the distribution of the terminal value we will condition
on the endpoint. This keeps the error multiplicative even when the
tail probability is arbitrarily small.

\begin{proof}[Proof of Proposition~\ref{prop:interior}]
Use $B(z,64s)$ as a new parent ball. By translation and dilation
we may suppose that this ball is $U$, so $z=0$ and $s=1/64$.
Take $g$ from Lemma~\ref{lem:gauss}. Let $(W_t)$ be standard
$d$-dimensional Brownian motion starting at zero, with the usual
augmentation of its natural filtration $(\F_t)$. Put
\[
 T=s^2/d,\qquad
 M_t=\E[g(W_T)\mid\F_t],\qquad
 \sigma=\inf\{t\ge0:|W_t|\ge1/2\}\wedge T.
\]
For $t<T$, the process $M_t$ is the Gaussian average of $g$ at
$W_t$ with scale $\sqrt{d(T-t)}$. It has continuous paths on
$[0,T)$. Bounded martingale convergence and $\F_{T-}=\F_T$
give a continuous extension to $M_T=g(W_T)$ almost surely.

For stopping times $\tau\le\theta\le\sigma$, optional sampling
and conditional Jensen's inequality give
\begin{equation}\label{eq:stop}
 \E[|M_\theta-M_\tau|\mid\F_\tau]
 \le \E[|M_T-M_\tau|\mid\F_\tau]\le A .
\end{equation}
Indeed, on $\{\tau<T\}$ the strong Markov property
\cite[Chapter~2]{MP} gives the conditional law
$\gamma_{W_\tau,\sqrt{d(T-\tau)}}$ for $W_T$. Its parameters
satisfy \eqref{eq:gaussian}. On $\{\tau=T\}$ the increments vanish.

For $k\ge0$ write
\[
 \tau_k=\inf\{t\in[0,T]:|M_t-M_0|\ge2Ak\}\wedge\sigma,
 \qquad H_k=\{|M_{\tau_k}-M_0|\ge2Ak\},
\]
using $\inf\varnothing=\infty$. By continuity,
$H_{k+1}\subseteq H_k$ and $|M_{\tau_{k+1}}-M_{\tau_k}|\ge2A$
on $H_{k+1}$. Since $H_k\in\F_{\tau_k}$, \eqref{eq:stop} implies
\[
 2A\Prob(H_{k+1})
 \le \E[\one_{H_k}|M_{\tau_{k+1}}-M_{\tau_k}|]
 \le A\Prob(H_k).
\]
Iteration gives
\begin{equation}\label{eq:stoppedtail}
 \Prob\{|M_\sigma-M_0|>u\}\le 2\exp\bigl(-u(\log2)/(2A)\bigr).
\end{equation}

The Brownian bridge $\beta_t=W_t-(t/T)W_T$ is independent of
$W_T$, by joint Gaussianity and zero covariance. Doob's $L^2$
inequality applied to $|W_t|$ gives
\[
 \E\sup_{t\le T}|\beta_t|^2
 \le 2\E\sup_{t\le T}|W_t|^2+2\E|W_T|^2
 \le 10s^2.
\]
Given $W_T=y$ with $|y|\le2s$, the path has the law of
$(t/T)y+\beta_t$. Since $s=1/64$, the conditional probability
of remaining inside $B(0,1/2)$ up to $T$ is at least
\[
 1-\frac{10s^2}{(1/2-2s)^2}=\frac{89}{90}.
\]
On this event $M_\sigma=g(W_T)$. Integrating over the endpoints
in the tail gives
\[
 \frac{89}{90}\,\gamma_{0,s}\bigl(\{y\in B(0,2s):
        |g(y)-M_0|>u\}\bigr)
 \le\Prob\{|M_\sigma-M_0|>u\}.
\]
Divide by the retained mass and apply \eqref{eq:stoppedtail}.
Integration in $u$ gives $\int|g-M_0|\dd\nu_{0,s}\le C$, so
$|\nu_{0,s}g-M_0|\le C$. Moving the center to $\nu_{0,s}g$
changes the prefactor by at most an absolute factor. Now
$g=f-f_U$ on the support of $\nu_{0,s}$, proving both estimates
in \eqref{eq:int}.
\end{proof}

\section{From Gaussian estimates to ball averages}\label{sec:upper}

In this section we prove the two upper bounds. The first step gives
exponential estimates about convenient reference values. The estimates
have different rates and prefactors. The second step uses a common
argument to center them at the ball average and to fix the prefactor.

\subsection{The local estimate}
After a translation and a dilation take the parent to be $U$.
Write $\delta(y)=1-|y|$ and $m_*=m(0,1/128)$. Our aim is to
estimate $f-m_*$ on $\{\delta\ge\eta\}$, leaving a boundary layer
of relative volume at most $d\eta$.

\begin{lemma}\label{lem:path}
If $N_{1,U}(f)\le1$, $0<\eta\le1/2$ and $\delta(z)\ge\eta/2$, then
\begin{equation}\label{eq:path}
 |m(z,\eta/256)-m_*|\le C_0\sqrt d\log(2/\eta).
\end{equation}
\end{lemma}

\begin{proof}
Join $(0,1/128)$ to $(z,\eta/256)$ by the path
\[
 b=\frac{z}{1-\eta/2},\qquad
 z_v=(1-e^{-v})b,\quad s_v=e^{-v}/128,\qquad
 0\le v\le L=\log(2/\eta).
\]
We have $|b|\le1$, $\delta(z_v)\ge e^{-v}=128s_v$ and
$|\dot z_v|\le128s_v$. Thus Proposition~\ref{prop:interior}
applies along the full path.

Let $p_v$ be the density of $\gamma_{z_v,s_v}$. Differentiate
$\log p_v(y)$ at fixed $y$ using $\dot s_v=-s_v$, and then set
$y=z_v+s_vG/\sqrt d$. This gives
\[
 \left.\partial_v\log p_v(y)\right|_{y=z_v+s_vG/\sqrt d}
    =d-|G|^2+\frac{\sqrt d}{s_v}G\cdot\dot z_v .
\]
For standard Gaussian $G$, the two terms $d-|G|^2$ and
$\sqrt d\,G\cdot\dot z_v/s_v$ are orthogonal by symmetry.
Cauchy--Schwarz now gives
\[
 \|\partial_v p_v\|_1^2
 \le \int_{\R^d}|\partial_v\log p_v(y)|^2p_v(y)\dd y
 =2d+d|\dot z_v|^2/s_v^2\le(2+128^2)d .
\]
Consequently $\frac12\|p_v-p_w\|_1\le1/4$ whenever
$|v-w|\le c_0/\sqrt d$ for an absolute $c_0>0$.

Write $q_v$ for the density of $\nu_{z_v,s_v}$.
Since $\frac12\|q_v-p_v\|_1$ is precisely the discarded Gaussian
mass, it is at most $1/4$. For the above $v,w$ the common mass is
therefore
\[
 \int_{\R^d}\min(q_v,q_w)\dd y=1-\tfrac12\|q_v-q_w\|_1\ge\tfrac14.
\]
Denoting the corresponding means by $m_v$ and $m_w$, we get
\[
 \tfrac14|m_v-m_w|
 \le \int_U|f-m_v|q_v\dd y+\int_U|f-m_w|q_w\dd y\le C
\]
by \eqref{eq:int}. The path can be divided into
$\lceil L\sqrt d/c_0\rceil$ equal steps. Summing these differences
proves \eqref{eq:path}.
\end{proof}

The final scale $\eta/256$ in Lemma~\ref{lem:path} is independent of $z$.
Put $H_\eta=C_0\sqrt d\log(2/\eta)$ and let $k_\eta$ be the density
of $\nu_{0,\eta/256}$. For $\delta(y)\ge\eta$ we have
\begin{equation}\label{eq:unitmass}
 \int_{\{\delta(z)\ge\eta/2\}} k_\eta(y-z)\dd z=1 .
\end{equation}
Indeed the kernel is supported in the ball of radius $\eta/128$
and $\delta$ is $1$-Lipschitz. For $u>0$ let
$E=\{y\in U: |f(y)-m_*|>H_\eta+u\}$. By \eqref{eq:unitmass},
Tonelli's theorem and \eqref{eq:int},
\begin{align*}
 |E\cap\{\delta\ge\eta\}|
 &\le \int_{\{\delta(z)\ge\eta/2\}}\int_E k_\eta(y-z)\dd y\dd z\\
 &\le \int_{\{\delta(z)\ge\eta/2\}}
       \nu_{z,\eta/256}\{|f-m(z,\eta/256)|>u\}\dd z
 \le C V_d e^{-cu}.
\end{align*}
The remaining part has relative volume at most $1-(1-\eta)^d$.
It follows that
\begin{equation}\label{eq:layer}
 \Prob_U\{|f-m_*|>H_\eta+u\}\le d\eta+Ce^{-cu}.
\end{equation}
For $v\ge1$ take $\eta=e^{-v}$ and $u=v$. The threshold is then
at most $C_1\sqrt d\,v$. Substituting $v=t/(C_1\sqrt d)$ for
$t\ge C_1\sqrt d$ and increasing $C$ for smaller $t$ gives
\begin{equation}\label{eq:locraw}
 \Prob_U\{|f-m_*|>t\}\le C d\,e^{-ct/\sqrt d}
 \qquad(t>0).
\end{equation}

\subsection{The global estimate}
If $N_1(f)\le1$, we may use $B(z,64s)$ in Proposition~\ref{prop:interior}
for every $Q=B(z,s)$. On $Q$ the density of $\nu_{z,s}$ is at least
$(d/(2\pi e s^2))^{d/2}$. As in \cite[Proposition~4.2]{SZ}, we get
\[
 \frac{\mathrm d\Prob_Q}{\mathrm d\nu_{z,s}}
 \le \frac{(2\pi e/d)^{d/2}}{V_d}\le C\sqrt d
\]
by Stirling's formula for $V_d=\pi^{d/2}/\Gamma(1+d/2)$.
Consequently
\begin{equation}\label{eq:globraw}
 \Prob_Q\{|f-m(z,s)|>t\}\le C\sqrt d\,e^{-ct}
 \qquad(t>0).
\end{equation}

\subsection{Restoring the prefactor}
The first moment allows us to change both the center and the prefactor.

\begin{lemma}\label{lem:prefix}
Let $X$ have mean $\mu$ and $\E|X-\mu|\le1$. Suppose that
$\Prob\{|X-a|>t\}\le K e^{-t/S}$ for some $a\in\R$, $K,S\ge1$
and all $t>0$. Then $\Prob\{|X-\mu|>t\}\le 2e^{-t/D}$ for $t>0$,
where
\begin{equation}\label{eq:prefix}
 T=8S\log(4K),\qquad D=\max\{8S,T/\log(2T)\}.
\end{equation}
\end{lemma}

\begin{proof}
Let $X'$ be an independent copy of $X$. For $t\ge4$,
$\Prob\{|X'-\mu|\le t/2\}\ge1/2$. On this event, $|X-\mu|>t$
implies $|X-X'|>t/2$. Independence and the union bound give
\begin{equation}\label{eq:independent}
 \Prob\{|X-\mu|>t\}
 \le2\Prob\{|X-X'|>t/2\}
 \le4K e^{-t/(4S)} .
\end{equation}
For $t\ge T$ the last expression is at most $e^{-t/(8S)}$.
For $4\le t\le T$, Markov's inequality gives
$\Prob\{|X-\mu|>t\}\le1/t$. Since $\log(2t)/t$ decreases on
$[4,T]$, we have $1/t\le2\exp\bigl(-t\log(2T)/T\bigr)$.
For $0<t<4$ we use $1\le2e^{-t/(8S)}$. These three bounds
prove the lemma.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:main}]
On each test ball $Q$ we have $\E_Q|f-f_Q|\le1$.
Apply Lemma~\ref{lem:prefix} to \eqref{eq:locraw} and
\eqref{eq:globraw}, taking $C\ge1$ and $0<c\le1$ so that $K,S\ge1$.

Locally, $K=Cd$ and $S=\sqrt d/c$ give $T\asymp\sqrt d\log d$
and $\log(2T)\asymp\log d$, hence $D\lesssim\sqrt d$.
Globally, $K=C\sqrt d$ and $S=1/c$ give $T\asymp\log d$ and
$\log(2T)\asymp\log\log d$, hence $D\lesssim\log d/\log\log d$.

For general $f$, choose a Borel representative by modifying $f$
on a null set. This preserves all ball averages, oscillations and
tail probabilities. Let $P_M$ be the projection onto $[-M,M]$.
For each admissible ball $B$,
\[
 \osc_1(P_M f;B)
 \le2\E_B|P_M(f)-P_M(f_B)|\le2\osc_1(f;B).
\]
Apply the bounded case to $P_M(f)/2$. On every test ball $Q$,
$P_M(f)$ converges to $f$ almost everywhere and in $L^1(Q)$.
The means therefore converge. Fatou's lemma applied to the
indicators of the strict tails proves \eqref{eq:target} with at
most twice the denominator and the same prefactor.
\end{proof}

\section{The local lower bound}\label{sec:localexample}

Both examples attain their maximum on part of the outer shell of $U$.
We first relate this height and the measure of the level set to $D_2(d)$.

\subsection{A lower bound from a level set}
Let $F$ satisfy $N_{2,U}(F)\le C_*$ in the local problem or
$N_2(F)\le C_*$ in the global problem. Suppose that for some
$H>0$ and $b>0$,
\[
 |F_U|\le H/4,\qquad \Prob_U\{F=H\}\ge b .
\]
Testing $F/C_*$ on $U$ at $t=H/(2C_*)$ gives, in the corresponding
problem,
\begin{equation}\label{eq:plateau}
 D_2(d)\ge \frac{H}{2C_*\log(2/b)} .
\end{equation}
Indeed, the entire level set lies in the strict tail at this threshold.

Let $Z$ be uniform on $U$. Then $X=a+rZ$ is uniform on $B(a,r)$.
By symmetry and $\E|Z|^k=d/(d+k)$ for $k>0$,
\begin{equation}\label{eq:moments}
 \E(a\cdot Z)^2=\frac{|a|^2}{d+2},\qquad
 \E(1-|Z|^2)^2=1-\frac{2d}{d+2}+\frac d{d+4}
 =\frac8{(d+2)(d+4)}.
\end{equation}
Write $x_+=\max(x,0)$ and $\log_+ x=(\log x)_+$ for $x>0$.
The density of $\sqrt d\,Z_1$ is
\[
 q_d(u)=\frac{V_{d-1}}{\sqrt d\,V_d}
       \left(1-\frac{u^2}{d}\right)_+^{(d-1)/2}.
\]
The volume factor is comparable to one by Stirling's formula.
Using $\log(1-v)\le-v$ for $0\le v<1$ and
$\log(1-v)\ge-2v$ for $0\le v\le1/2$ gives
\begin{equation}\label{eq:density}
 q_d(u)\le Ce^{-u^2/4}\quad (u\in\R),\qquad
 q_d(u)\ge ce^{-u^2}\quad (|u|\le\sqrt{d/2}).
\end{equation}
In particular $\Prob\{\sqrt d\,Z_1>u\}\le Ce^{-u^2/4}$ for $u\ge0$.
This follows by integration for $u\ge1$ and a change of constant
for smaller $u$.

Given $Z_1=x$ with $|x|<1$, the remaining coordinates are uniform
in the $(d-1)$-ball of radius $\sqrt{1-x^2}$. Thus for $d\ge2$,
\begin{equation}\label{eq:shell}
 \Prob\{1-|Z|^2\le d^{-1}\mid Z_1=x\}
 =1-\left(1-\frac1{d(1-x^2)}\right)_+^{(d-1)/2}
 \ge 1-e^{-1/4}.
\end{equation}
Any restriction on $Z_1$ therefore retains a fixed fraction of its
mass in the shell.

\subsection{A logarithmic profile on a cap}
For an interior ball $B(a,r)\subseteq U$, the condition
$|a|\le1-r$ forces $1-|a|^2-r^2\ge2r(1-r)$. For $r\le1/2$
the right-hand side is at least $r$, while the fluctuations of
$1-|X|^2$ are of order at most $r/\sqrt d$. This permits a factor
$\sqrt d$ in front of a logarithm. A cutoff in one coordinate
will control the remaining balls, whose radii are close to one.

\begin{proposition}\label{prop:local}
For every sufficiently large $d$ there is a bounded nonnegative
function $F$ on $U$ with
\[
 N_{2,U}(F)\le C,\qquad |F_U|\le C,\qquad
 \Prob_U\left\{F=\tfrac12\sqrt d\log d\right\}\ge cd^{-64}.
\]
\end{proposition}

\begin{proof}
Put $T_d=6\sqrt{\log d}$ and define
\[
 \phi(x)=\min\{1,(\sqrt d\,x_1-T_d)_+\},\qquad
 \ell(u)=\log_+\frac{d^{-1/2}}{\max\{u,d^{-1}\}}.
\]
On $U$ set
\begin{equation}\label{eq:cap}
 F(x)=\sqrt d\,\phi(x)\ell(1-|x|^2),\qquad
 H=\tfrac12\sqrt d\log d .
\end{equation}
Then $0\le F\le H$. For $X=a+rZ$ uniform on $B(a,r)\subseteq U$,
write
\[
 m=1-|a|^2-r^2\ge2r(1-r),\qquad
 Y=1-|X|^2=m-2r\,a\cdot Z+r^2(1-|Z|^2).
\]

\step{Balls of radius at most $1/2$}
Here $m\ge r$, and \eqref{eq:moments} gives
$\E|Y-m|^2\le Cr^2/d$. On $\{Y\ge m/2\}$, the truncations
in $\ell$ and the mean value theorem give
$|\ell(Y)-\ell(m)|\le2|Y-m|/m$. On $\{Y<m/2\}$ one has
$a\cdot Z>m/(4r)\ge1/4$. This event has probability at most
$Ce^{-cd}$ by rotational invariance, $|a|\le1$ and
\eqref{eq:density}. Consequently
\[
 d\,\E|\ell(Y)-\ell(m)|^2
 \le C r^2/m^2+Cd(\log d)^2e^{-cd}\le C.
\]
Also $\E|\phi(X)-\phi(a)|^2\le dr^2\E Z_1^2\le r^2$ and
\[
 \sqrt d\,r\ell(m)\le \sqrt d\,r
       \log_+\frac1{\sqrt d\,r}\le 1/e .
\]
Comparison with the constant $\sqrt d\,\phi(a)\ell(m)$ yields
\begin{align*}
 \Var F(X)&\le \E|F(X)-\sqrt d\,\phi(a)\ell(m)|^2\\
 &\le 2d\,\E|\ell(Y)-\ell(m)|^2+2d\,\ell(m)^2r^2\le C .
\end{align*}

\step{Balls of radius greater than $1/2$}
If $m\ge2/\sqrt d$, then $F(X)>0$ implies
$Y<1/\sqrt d\le m/2$. Hence
\[
 a\cdot Z>\frac m{4r}\ge\frac{1-r}2\ge\frac{|a|}2 .
\]
The event is empty for $a=0$ and otherwise has probability at most
$Ce^{-cd}$. If $m<2/\sqrt d$, then
$|a|\le1-r\le m/(2r)<2/\sqrt d$. In this case $\phi(X)>0$
requires
\[
 \sqrt d\,Z_1>(T_d-2)/r\ge T_d-2\ge4\sqrt{\log d}.
\]
Its probability is at most $Cd^{-4}$ by \eqref{eq:density}.
In either case
$\Var F(X)\le \E F(X)^2\le CH^2(e^{-cd}+d^{-4})\le C$.
Taking $a=0$ and $r=1$ also gives $|F_U|\le C$.

\step{The high values}
We have $F(x)=H$ whenever
\[
 T_d+1\le\sqrt d\,x_1\le T_d+2,\qquad
 1-|x|^2\le d^{-1}.
\]
For sufficiently large $d$, $T_d+2\le8\sqrt{\log d}\le\sqrt{d/2}$.
The interval has length one, and its density is bounded below by
$cd^{-64}$ throughout. Applying \eqref{eq:shell} proves the
asserted measure estimate.
\end{proof}

For large $d$, $|F_U|\le C\le H/4$ with $H$ as in \eqref{eq:cap}.
Taking $b=cd^{-64}$ in \eqref{eq:plateau} gives
$D_2^{\loc}(d)\gtrsim\sqrt d\log d/\log(2d^{64}/c)\gtrsim\sqrt d$.

\section{The global lower bound}\label{sec:globalexample}

Balls crossing the unit sphere need not satisfy $|a|+r\le1$.
We place the logarithmic profile on both sides of the sphere and
restrict it to a slab of width comparable to $1/(\sqrt d\,(\log d)^2)$.
The slab controls the second moment on large balls. On small balls
we estimate the measure of a thin spherical shell.

\begin{proposition}\label{prop:global}
For every sufficiently large $d$ there is a bounded nonnegative
function $F$ on $\R^d$ satisfying
\[
 N_2(F)\le C,\qquad |F_U|\le C,\qquad
 \Prob_U\left\{F=\tfrac12\log d-2\log\log d\right\}
 \ge\frac{c}{(\log d)^2}.
\]
\end{proposition}

\begin{proof}
Write $L=\log d$, $\delta=L^{-2}$ and $\eta=d^{-1/2}$.
Let $\chi(t)=\min\{1,(2-2|t|)_+\}$. This function equals one on
$[-1/2,1/2]$ and vanishes outside $[-1,1]$. Set
\begin{equation}\label{eq:slab}
 \begin{aligned}
 S(x)&=\sqrt d\,(|x|^2-1),&
 \phi(x)&=\chi(\sqrt d\,x_1/\delta),\\
 h(x)&=\log_+\frac{\delta}{\max\{\eta,|S(x)|\}},&
 F(x)&=\phi(x)h(x).
 \end{aligned}
\end{equation}
The maximum value of $F$ is $H=\log(\delta/\eta)
=\tfrac12\log d-2\log\log d\asymp L$. Fix any $B(a,r)$ in $\R^d$
and take $X=a+rZ$ as before.

\step{Large balls}
If $r\ge1/4$, the density of $\sqrt d\,X_1$ is bounded by $C/r$
by \eqref{eq:density}. Hence
\begin{equation}\label{eq:large}
 \Var F(X)\le \E F(X)^2\le H^2\Prob\{|\sqrt d\,X_1|\le\delta\}
      \le CH^2\delta/r\le C.
\end{equation}

\step{Small balls}
Suppose $r<1/4$ and $F$ is nonzero somewhere on $B(a,r)$.
A point $x$ in this ball then satisfies
$\bigl||x|^2-1\bigr|<\delta/\sqrt d$, so $2/3\le|a|\le3/2$
for large $d$. Put $m=\sqrt d\,(|a|^2+r^2-1)$. We claim that
\begin{equation}\label{eq:twosided}
 \E|S(X)-m|^2\le Cr^2,\qquad
 \Prob\{|S(X)|\le u\}\le Cu/r\quad(u>0).
\end{equation}
The first estimate follows from \eqref{eq:moments} and the identity
\[
 S(X)-m=2r\sqrt d\,a\cdot Z-r^2\sqrt d\,(1-|Z|^2).
\]
For the second, slice $U$ in the direction $e=a/|a|$.
On each line $Z=w+te$ with $w\perp e$ the derivative is
\[
 \frac{\mathrm d}{\mathrm dt}S(a+r(w+te))
     =2r\sqrt d\,(|a|+rt)\ge cr\sqrt d
     \qquad (|t|\le1).
\]
Thus the part of each slice on which $|S(X)|\le u$ has length
at most $Cu/(r\sqrt d)$. Integrating over the projection of $U$
and using $V_{d-1}/V_d\lesssim\sqrt d$ proves \eqref{eq:twosided}.

\step{The logarithm on small balls}
Define
\[
 Y=\max\{\eta,|S(X)|\},\qquad
 A=\max\{\eta,r,|m|\},\qquad h_0=\log_+(\delta/A).
\]
Since $x\mapsto x_+$ is $1$-Lipschitz,
$|h(X)-h_0|\le|\log(Y/A)|$. For the positive part of the
logarithm use $Y\le A+|S(X)-m|$. By \eqref{eq:twosided},
\[
 \E\bigl(\log_+(Y/A)\bigr)^2\le Cr^2/A^2\le C.
\]
For $v\ge\log2$, the event $Y<Ae^{-v}$ implies $r+|S(X)-m|>A/2$
since $A\le Y+r+|S(X)-m|$. If $r<A/4$, then $|S(X)-m|>A/4$
on this event, so Chebyshev's inequality and \eqref{eq:twosided}
bound its probability by $C(r/A)^2$. If $r\ge A/4$, use
$1\le16(r/A)^2$. Also $|S(X)|<Ae^{-v}$ on the event, so the
second bound in \eqref{eq:twosided} gives
\[
 \Prob\{Y<Ae^{-v}\}
 \le C\min\left\{(r/A)^2,(A/r)e^{-v}\right\}
 \le Ce^{-2v/3}.
\]
The last inequality uses the geometric mean with weights $1/3$
and $2/3$. Integrating against $2v\dd v$ for $v\ge\log2$ and
using the bound one on the remaining interval proves
$\E|h(X)-h_0|^2\le C$.

Finally, $\E|\phi(X)-\phi(a)|^2\le4dr^2\E Z_1^2/\delta^2
\le4r^2/\delta^2$ and
\[
 (r/\delta)h_0\le (r/\delta)\log_+(\delta/r)\le1/e .
\]
Comparison with $\phi(a)h_0$ gives
\[
 \Var F(X)\le2\E|h(X)-h_0|^2+
      2h_0^2\E|\phi(X)-\phi(a)|^2\le C .
\]
Together with \eqref{eq:large} this proves $N_2(F)\le C$ and
$|F_U|\le C$.

\step{The high values}
On the subset of $U$ given by
\[
 |\sqrt d\,x_1|\le\delta/2,\qquad 1-|x|^2\le1/d,
\]
we have $\phi(x)=1$, $|S(x)|\le\eta$ and $F(x)=H$.
Equations \eqref{eq:density} and \eqref{eq:shell} give this set
relative measure at least $c\delta$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
In Proposition~\ref{prop:global}, $H=\tfrac12\log d-2\log\log d$
tends to infinity, so $|F_U|\le C\le H/4$ for large $d$.
Applying \eqref{eq:plateau} with $b=c(\log d)^{-2}$ gives
\[
 D_2^{\glob}(d)\gtrsim
 \frac{\tfrac12\log d-2\log\log d}
      {\log(2(\log d)^2/c)}
 \gtrsim\frac{\log d}{\log\log d}.
\]
This proves the remaining lower bound in \eqref{eq:global}.
The endpoint comparisons in Section~\ref{sec:intro} finish the proof.
\end{proof}

\begin{remark}[Allowing the prefactor to vary]\label{rem:rate}
For bounded Borel $f$ with $N_1(f)\le1$, \eqref{eq:globraw} and
\eqref{eq:independent} give
$\Prob_B\{|f-f_B|>t\}\le C\sqrt d\,e^{-ct}$ on every ball for
$t\ge4$. Increasing $C$ covers $0<t<4$ since the probability is
at most one. The truncation argument in Section~\ref{sec:upper}
then gives the bound for general $f$ with $N_1(f)\le1$, with
$c$ replaced by $c/2$.

Conversely, suppose that the tail bound
$A_d e^{-\lambda t}$ holds at some fixed $\lambda>0$ for every
$f$ with $N_2(f)\le1$. After normalization, the example of
Proposition~\ref{prop:global} exceeds its mean by more than
$c_0\log d$ on a set of relative measure at least $c/(\log d)^2$
in $U$, with $c_0>0$ absolute. Thus
\[
 A_d\ge \frac{c\,d^{c_0\lambda}}{(\log d)^2}.
\]
This explains the distinction between a dimension-independent
exponential rate and the fixed-prefactor estimate \eqref{eq:target}.
\end{remark}

\section*{Use of generative AI}
OpenAI Codex assisted in developing the mathematical arguments and
in drafting and typesetting the manuscript.

\end{document}